\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,booktabs,microtype,tikz}
\usetikzlibrary{arrows.meta,positioning}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage{xcolor}
\definecolor{webgreen}{RGB}{0,106,52}
\usepackage[unicode,colorlinks=true,linkcolor=red!60!black,citecolor=blue!70!black,urlcolor=webgreen]{hyperref}
\newtheorem{introtheorem}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\LL}{\mathcal L}

\tikzset{proofbox/.style={draw,rounded corners=2pt,thin,align=center,text width=4cm,inner sep=4pt,font=\footnotesize},main/.style={proofbox,thick,fill=black!6},external/.style={proofbox,draw=blue,dashed},arr/.style={-{Stealth[length=2.2mm]},thin}}
\author{Santiago Pineda Montoya}
\address{Independent researcher, Colombia}
\email{sapinedamoscience@gmail.com}
\author{Vedran Men\dj{}u\v{s}i\'c}
\address{Independent researcher, Croatia}
\date{28 December 2026. Research manuscript (R10)}
\title[Excellent lifts for binomial periods]{Excellent Frobenius lifts for multivariate binomial periods}
\begin{document}
\begin{abstract}
For a product of arbitrary integral powers at least two of independent binomial coefficients with a common top index, we construct simultaneous integral coordinates and the corresponding excellent lift of Frobenius. At every prime $p\ge5$, blocks of length $p^r$ in the top index are congruent modulo $p^{2r}$ to blocks of length $p^{r-1}$ at the lifted parameters times the period quotient. We prove a first derivative version for restricted power series in all the indices. The proof uses an exact action on logarithmic solutions and a kernel on which every digit contributes two powers of $p$. We classify the second derivative identities compatible with zero extension at the boundary. One such identity records the quadratic period of a four-parameter family of double planes.
\end{abstract}
\maketitle
\tableofcontents
\section{Introduction}\label{s:intro}
For an integer $d\ge1$ let $X=(t,s_1,\ldots,s_d)$, $m=(n,k_1,\ldots,k_d)$.
Fix integers $b_i\ge2$ for $1\le i\le d$. Write
\[
 A_m=\prod_{i=1}^d\binom{n}{k_i}^{b_i},\qquad
 f(X)=\sum_m A_m X^m,\qquad
 K_r(k;X)=\sum_{kp^r\le n<(k+1)p^r}\ \sum_{m_0=n}A_m X^m.
\]
All indices are nonnegative and the support is $k_i\le n$.
We ask how many $p$-adic digits of a block are determined by the next shorter block. A central feature of this question is the simultaneous displacement of the parameters $s_i$, even when eventually one wants a single variable.

Dwork's congruences \cite{Dwork} explain the appearance of period quotients. For periods of Laurent polynomials with a unique interior lattice point, see Mellit and Vlasenko \cite{MV}. Beukers and Vlasenko \cite[\S7]{BV} treat excellent lifts in a crystalline framework. Coordinate integrality for factorial ratios is itself an extensive subject. We refer in particular to Delaygue \cite{Delaygue} for multivariate criteria. Our aim is a block identity for this explicit class, including arbitrary upper digits, a simultaneous change of all the variables and a version with inserted functions of the indices. The argument will use the coefficient recurrences directly.

Put $H_n=\sum_{\ell=1}^n 1/\ell$, $H_0=0$. Set
\begin{align}
 B_{0,m}&=A_m\sum_{i=1}^d b_i(H_n-H_{n-k_i}),&
 B_{i,m}&=b_iA_m(H_{n-k_i}-H_{k_i})\quad(i>0),\label{e:coeff}\\
 g_j&=\sum_m B_{j,m} X^m,&
 h_j&=g_j/f,\qquad Q_j=X_j\exp h_j. \notag
\end{align}
All the $B_{j,m}$ vanish off the support by definition. We write $D_i=X_i\partial_{X_i}$. At a fixed prime use the $p$-adic completion $R$ of $\Z_p[s_1,\ldots,s_d][[t]]$. The series occurring in the statements without insertions have polynomial coefficients in $s$ at each degree in $t$.

\subsection*{Main results}
\begin{introtheorem}[Simultaneous lift and blocks]\label{A}
For each $d\ge1$, $b_i\ge2$ and prime $p\ge5$, the coordinate ratios $Q_j/X_j$ and the inverse ratios are integral over $\Z_p$ in the sense of coefficientwise integrality. There is a unique $Y_i=X_i^p(1+O(t))$ satisfying
\[
 Q(Y)=Q(X)^p,\qquad Y_i/X_i^p\in1+ptR.
\]
For every $r\ge1$ and $k\ge0$ one has
\begin{equation}\label{e:main}
 K_r(k;X)\equiv\frac{f(X)}{f(Y)}K_{r-1}(k;Y)\pmod{p^{2r}} .
\end{equation}
\end{introtheorem}

For an insertion $\lambda(m)\in R\langle m\rangle$, a power series whose coefficients tend $p$-adically to zero, add the factor $\lambda(m)$ to the summands of $K_r$ and denote the result by $K_r(k;X;\lambda)$. Define
\[
 \mathcal A_X\lambda=\sum X^m A_m\lambda(m),\qquad
 \mathcal B_{j,X}\lambda=\sum X^m\big[B_{j,m}\lambda(m)+A_m\partial_j\lambda(m)\big],
\]
where $\partial_j=\partial/\partial m_j$. These series are meaningful coefficientwise after allowing rational coefficients. Put
$\mathcal C_{j,X}=\mathcal B_{j,X}-h_j(X)\mathcal A_X$.
A parameter appearing in the coefficients of an insertion is held fixed, also when the evaluation point changes.

\begin{introtheorem}[Insertions]\label{B}
Under the hypotheses of Theorem~\ref{A}, for every restricted integral $\lambda$ there is a unique affine $\mu$ over $R$ with
\[
 \mathcal A_Y\mu=\mathcal A_X\lambda,\qquad
 \mathcal C_{j,Y}\mu=p\mathcal C_{j,X}\lambda\quad(0\le j\le d).
\]
Then for $r\ge1$, $k\ge0$,
\[
 K_r(k;X;\lambda)\equiv K_{r-1}(k;Y;\mu)\pmod{p^{2r}}.
\]
\end{introtheorem}
Theorems~\ref{A} and \ref{B} are proved in Section~\ref{s:transfer}. In Section~\ref{s:second} a second logarithmic derivative gives an exact additional formula. Section~\ref{s:examples} explains the specialization to trinomial periods and the limitations of the result.

\section{Proof strategy and dependencies}
Each digit acts on restricted series by a linear operator. Its image is affine modulo $p^2$. To keep that gain at every iteration we retain the value and all first logarithmic solutions. Together they detect the full affine part, including at parameters with nonzero constant $s_i$.
\begin{center}
\begin{tikzpicture}[x=4.8cm,y=1.52cm]
\node[proofbox] (a) at (0,0) {Digit interpolation\\ Lemma~\ref{l:digit}};
\node[proofbox] (b) at (-1,-1) {Coordinate integrality\\ Proposition~\ref{thm:frob}};
\node[proofbox] (c) at (0,-1) {Exact splitting\\ Lemma~\ref{l:split}};
\node[proofbox] (d) at (1,-1) {Quadratic transport\\ Proposition~\ref{p:quad}};
\node[proofbox] (e) at (-.5,-2) {Affine detection\\ Lemma~\ref{l:detect}};
\node[proofbox] (f) at (.5,-2) {Transport\\ Lemma~\ref{l:exact}};
\node[main] (g) at (0,-3) {Theorem~\ref{B}\\ Insertions};
\node[main] (h) at (0,-4) {Theorem~\ref{A}\\ Block congruence};
\foreach \u/\v in {a/b,a/c,a/d,b/e,c/f,c/e,e/g,f/g,g/h}
\draw[arr] (\u)--(\v);
\end{tikzpicture}
\end{center}
Thin boxes are internal steps and shaded boxes are main conclusions. The integral coordinate change in the left branch enters the centered form of the transport identity. The extra branch on the right is independent of the congruence argument.
The variables have different roles. The interval defining a block
only constrains the top index. Differentiating in the lower indices
remembers how the binomial parameters move when one digit is
removed. This is exactly the information needed for derivatives
transverse to a one-dimensional modular family. The quadratic
coordinate reappears in the comparison with the symmetric square
of an elliptic variation at the CM point of discriminant $-8$. No external period theorem is needed.

\section{Digit interpolation and coordinates}\label{s:digits}
Write $0\le a<p$ for a vector of $d+1$ digits. Denote by $H$ and $B_j$ the sums of the terms of $f$ and $g_j$ with $n<p$. Their coefficients are integral. We start with the identities responsible for the two powers per digit.
\begin{lemma}\label{l:digit}
For each digit $a$ there is a restricted series
$W_a\in\Z_p\langle m\rangle$ satisfying
\begin{align}
 A_{pm+a}&=W_a(m)A_m,\notag\\
 p B_{j,pm+a}&=W_a(m) B_{j,m}+(\partial_j W_a)(m) A_m,\label{eq:block}\\
 W_a(m)&=A_a+p\sum_i B_{i,a}m_i+p^2 V_a(m),\quad
 V_a\in\mathbb Z_p\langle m_0,\ldots,m_d\rangle .\notag
\end{align}
\end{lemma}
\begin{proof} For $-p<b<p$ put
\[
 U_b(l)=\prod_{h=0}^{l-1}\prod_{r=1}^{p-1}(ph+r)\cdot
 \begin{cases}
 \prod_{r=1}^b(pl+r),& b\ge0,\\
 \displaystyle\prod_{r=b+1}^{-1}(pl+r)^{-1},&b<0 .
 \end{cases}
\]
For $b<0$, $(pl+b)!=p^l l!U_b(l)/(pl)$ when $l>0$.
In $W_a$ use the product over $i>0$ of the $b_i$th powers of
\[
 \frac{U_{a_0}(m_0)}
 {U_{a_i}(m_i)U_{a_0-a_i}(m_0-m_i)}
 \begin{cases}
 1,&a_0\ge a_i,\\
 p(m_0-m_i),&a_0<a_i.
 \end{cases}
\]
This proves the first formula on the support. A carry on the boundary
produces a double zero. Outside the support of $A_m$ both sides vanish.

Normalize the full blocks by removing $((p-1)!)^l$, which cancels
identically in the ratio. Their logarithm becomes
\[
 \sum_{k\ge1}\frac{(-1)^{k-1}p^k}{k}
 \sum_{r=1}^{p-1}r^{-k}\sum_{h=0}^{l-1}h^k .
\]
The final polynomial has denominators dividing the least common multiple
of $1,\ldots,k+1$, by summing in the falling-factorial basis.
The valuations are at least $k-v_p(k)-\lfloor\log_p(k+1)\rfloor$
and tend to infinity. They are at least two for $k\ge2$ and $p\ge5$.
For $k=1$ use $\sum r^{-1}\equiv0\pmod p$. The exponentials are
therefore $1$ modulo $p^2$ coefficientwise. The short blocks yield the
linear term in \eqref{eq:block} directly.

For the exact derivative, the normalized full-block logarithmic
derivative at $l$ differs from its value at zero by
$p\sum_{1\le r\le pl,\ p\nmid r}1/r$. This follows by differentiating
the unit-step difference of the interpolating logarithm and telescoping.
The additive constant cancels in every factorial ratio. Short blocks
extend or shorten the sum. In fact $pH_{pl+b}-H_l$ is the prime-to-$p$
sum through $pl+b$ times $p$, less $1/l$ if $b<0$. The latter term
is supplied by the separated factor $pl$ with the required sign.
This proves the middle identity in \eqref{eq:block}, including zeros
by the double-zero observation.

\end{proof}

\begin{proposition}\label{thm:frob}
The integrality and uniqueness assertions of Theorem~\ref{A} hold. Moreover all $D_i h_j$ are integral and
\[
 Y_i/X_i^p\equiv 1+p B_i/H,\qquad
 H\equiv f(X)/f(Y)\pmod{p^2}.
\]
\end{proposition}
\begin{proof}
Set $Z=X^p$. The digit expansion gives
\begin{equation}\label{eq:frob0}
 f(X)\equiv H f(Z)+p\sum_i B_i (D_i f)(Z)\pmod {p^2}.
\end{equation}
Subtract $h_j(Z)f(X)$ from $p g_j(X)$. The contribution of digit $a$,
with $X^a$ removed, is
\[
 [W_a(D),h_j]f+(\partial_j W_a)(D)f
\]
at $Z$, with the commutator taken against multiplication by $h_j$.
For a restricted integral series $V$, the commutator term contributed by
the coefficient of $Z^b$ in $h_j$ contains the difference
$V(m+b)-V(m)$, divisible by the ideal generated by the $b_i$.
It is integral if every $b_i[h_j]_b$ is integral.
Induct on positive $t$-degree $n$. On the right only degrees
$\le n/p$ of the $h_j$ are required, so the observation applies by
induction. In view of \eqref{eq:block}, division by $f(X)$ gives
\begin{equation}\label{eq:frob1}
 p h_j(X)-h_j(Z)\equiv
 p\sum_i\frac{B_i}{H}(\delta_{ij}+(D_i h_j)(Z))\pmod {p^2}.
\end{equation}
In particular the left side belongs to $p\mathbb Z_p$ degree by
degree. This proves integrality of $D_i h_j$ at the new degree too,
since every exponent from $h_j(Z)$ is a multiple of $p$ and its
corresponding derivative before substitution is integral by induction.

If $e=\exp h_j$, then $e(X)^p/e(Z)\in 1+pt\mathbb Z_p[s][[t]]$.
Induct on degree in $e(X)^p=e(Z)(1+pt\cdots)$. The unknown coefficient
occurs with factor $p$ and the known terms agree modulo $p$ by
Frobenius. This proves integrality. The inverse coordinate change is
integral by successive $t$-adic substitution since $Q_i/X_i=1+O(t)$.
Substituting $Z_i(1+p B_i/H)$ into $Q$ now gives $Q(X)^p$ modulo
$p^2$ by \eqref{eq:frob1} and first-order Taylor expansion.
Inverting proves the first congruence. Substitution in
\eqref{eq:frob0} proves the second.
\end{proof}

\section{The transfer on inserted functions}\label{s:transfer}
In order to separate algebra from specialization let $S$ be any $p$-torsion-free, $p$-adically complete and separated $\Z_p$-algebra. Let $X,Z$ be parameter vectors in $S$ together with $\Delta_i\in1+pS$ satisfying $X_i^p=\Delta_i Z_i$. Thus $\Delta=X^p/Z$ is specified even in a chart with zeros. For $\lambda\in S\langle m\rangle$ set
\begin{equation}\label{e:operator}
 (\LL_{X,Z}\lambda)(m)=
  \exp(m\cdot\log\Delta)\sum_{0\le a<p}X^aW_a(m)\lambda(pm+a).
\end{equation}
Both logarithm and exponential converge in their indicated rings.

\begin{lemma}\label{l:split}
The image of \eqref{e:operator} consists of series constant modulo $p$ and affine modulo $p^2$. For $r\ge1$ one has
\begin{equation}\label{e:split}
 K_r(k;X;\lambda)=K_{r-1}(k;Z;\LL_{X,Z}\lambda).
\end{equation}
\end{lemma}
\begin{proof}
Each of the three factors depending on $m$ is constant modulo $p$ and affine modulo $p^2$ by the exponential expansion, \eqref{eq:block} and integral Taylor expansion at $a$. This property is stable under multiplication. For the identity, write each index uniquely as $pm+a$. Its quotient vector lies on the support whenever $pm+a$ does. In the reverse direction missing terms are killed by $W_a$. Use $X^{pm}=\Delta^m Z^m$. The quotient in the first coordinate ranges exactly through the shorter block.
\end{proof}

Return to the formal ring $R$. Here $Z$ is a substitution divisible by $X^p$ componentwise with quotient in $1+pR$. Insertions and their derivatives can be evaluated before or after this substitution if the coefficients are frozen. When using rational coefficients of unbounded denominators, all statements are understood at each fixed degree in $t$.

\begin{lemma}[Integral detection]\label{l:detect}
The functionals $\mathcal A_X,\mathcal C_{j,X}$ take integral values in $R$ on restricted integral series. On affine functions their joint evaluation is an isomorphism onto $R^{d+2}$. Both assertions persist at $Z$. In particular if all these functionals vanish on an insertion affine modulo $p^2$, it belongs to $p^2R\langle m\rangle$.
\end{lemma}
\begin{proof}
Use $\lambda(D)X^m=\lambda(m)X^m$, with coefficients of $\lambda$ on the left. The identity
\[
 \mathcal C_{j,X}\lambda=[\lambda(D),h_j]f+(\partial_j\lambda)(D)f
\]
gives integrality by the difference argument in Proposition~\ref{thm:frob}. On the basis $1,m_0,\ldots,m_d$ the evaluation matrix divided by $f$ is
\[
 \begin{pmatrix}
 1 & (D_i f/f)_i\\
 0 & (\delta_{ji}+D_i h_j)_{j,i}
 \end{pmatrix}.
\]
At $t=0$ this is the identity, and $f$ is a unit. Evaluation at $Z$ preserves these properties. For the last assertion reduce the evaluation matrix modulo $p^2$.
\end{proof}

\begin{lemma}[Transport of the first derivatives]\label{l:exact}
For a formal substitution as above,
\begin{align*}
 \mathcal A_Z\LL_{X,Z}&=\mathcal A_X,\\
 \mathcal B_{j,Z}\LL_{X,Z}&=p\mathcal B_{j,X}+(\log\Delta_j)\mathcal A_X.
\end{align*}
In particular $\mathcal C_{j,Y}\LL_{X,Y}=p\mathcal C_{j,X}$ at the lift of Theorem~\ref{A}.
\end{lemma}
\begin{proof}
The first assertion follows by summing \eqref{e:split}. Differentiating \eqref{e:operator} with respect to $m_j$ gives three terms. Differentiation of $\Delta^m$ gives the logarithm. Differentiation of $W_a$ combines with the $B_{j,m}$ term by \eqref{eq:block}, and differentiation of $\lambda(pm+a)$ supplies the factor $p$. The last assertion uses
\[
 \log(X_j^p/Y_j)=h_j(Y)-p h_j(X),
\]
an exact identity in formal power series by the definition of $Y$.
\end{proof}

\begin{proof}[Proof of Theorems~\ref{B} and \ref{A}]
Write $\mathcal K_X$ for the kernel of the joint evaluation of Lemma~\ref{l:detect}. It is saturated for multiplication by $p$, since its target is torsion-free. Along the successive excellent lifts $X_0=X$, $X_{j+1}=Y(X_j)$ let $\LL_j=\LL_{X_j,X_{j+1}}$. Lemmas~\ref{l:split}--\ref{l:exact} give
\begin{equation}\label{e:kernel}
 \LL_j\mathcal K_{X_j}\subset p^2\mathcal K_{X_{j+1}} .
\end{equation}
Indeed the output lies in the target kernel, is affine modulo $p^2$ and hence vanishes modulo $p^2$. By Lemma~\ref{l:detect} there is a unique affine $\mu$ with the evaluations in Theorem~\ref{B}. The difference $\LL_0\lambda-\mu$ is also affine modulo $p^2$ and belongs to the kernel, so is in $p^2\mathcal K_{X_1}$. Applying \eqref{e:kernel} another $r-1$ times and using \eqref{e:split} proves Theorem~\ref{B}. For $\lambda=1$ the centered derivatives vanish and $\mu=f(X)/f(Y)$. This proves \eqref{e:main} and completes Theorem~\ref{A}.
\end{proof}

\section{A quadratic derivative}\label{s:second}
There is further information in the interpolation when $d=3$ and $b_1=b_2=b_3=2$. Define the quadratic form and its bilinear polarization by
\[
 B(z)=(2z_0+z_1+z_2+z_3)^2-\sum_{i=1}^3 z_i^2,\qquad
 B(z,w)=\tfrac12\big(B(z+w)-B(z)-B(w)\big).
\]
Here $B$ without subscripts denotes the form. Write $\mathbf B_m=(B_{j,m})_{0\le j\le3}$, $H_n^{(2)}=\sum_{\ell=1}^n\ell^{-2}$ and
\[
 C_m=\frac{B(\mathbf B_m)}{A_m}-24A_m H_n^{(2)}
\]
on the support, and zero elsewhere. Introduce formal logarithms $L_i$ of the variables, with $D_iL_j=\delta_{ij}$. Define a column $\mathfrak p$ of six series by
\[
 \mathfrak p(X)=\sum_m X^m
 \begin{pmatrix}
 A_m\\ A_m L+\mathbf B_m\\ A_m B(L)+2B(L,\mathbf B_m)+C_m
 \end{pmatrix}.
\]
For any insertion, $\lambda(D)$ acts on $X^m P(L)$ by the rule $\lambda(m+\partial_L)P(L)$ times $X^m$. In particular the Taylor expansion ends in degree two.

\begin{proposition}[Quadratic transport]\label{p:quad}
For the formal substitutions of Lemma~\ref{l:exact} take $L_Z=pL_X-\log\Delta$. With all coefficients frozen during differentiation,
\begin{equation}\label{e:quad}
 (\LL_{X,Z}\lambda)(D_Z)\mathfrak p(Z)=
 \operatorname{diag}(1,pI_4,p^2)\,\lambda(D_X)\mathfrak p(X).
\end{equation}
\end{proposition}
\begin{proof}
The needed identity in addition to \eqref{eq:block} is
\begin{equation}\label{e:second}
 A_m B(\partial)W_a+2B(\partial W_a,\mathbf B_m)+W_a C_m
 =p^2 C_{pm+a}.
\end{equation}
We verify the second logarithmic derivatives. Let $U(l)$ denote the normalized full-block product of Lemma~\ref{l:digit}. Its interpolated logarithm $u(l)$ satisfies
\[
 u(l+1)-u(l)=\log\prod_{r=1}^{p-1}(1+pl/r).
\]
The product is invariant under $l\mapsto-1-l$, by replacing $r$ with $p-r$. Hence $u(-l)=-u(l)$, first by the difference equation at integers, then by continuity. Thus $u''(0)=0$, and twice differentiating the difference equation gives
\[
 u''(l)=-p^2 H_{pl}^{(2)}+H_l^{(2)}
\]
for every nonnegative integer $l$. The short blocks replace $pl$ by $pl+b$. When $b<0$ the factor $(pl)^{-1}$ in the factorial has second logarithmic derivative $1/l^2$, as required for the removed multiple. In contracting with $B(\partial)$, all arguments $m_i$ and $m_0-m_i$ contribute zero since
\[
 B(e_i)=B(e_0-e_i)=0\quad (1\le i\le3).
\]
The six numerator factorials have argument $m_0$ and $B(e_0)=4$. Thus, wherever both coefficients are nonzero,
\[
 B(\partial)\log W_a=-24(p^2 H_{pm_0+a_0}^{(2)}-H_{m_0}^{(2)}).
\]
Here logarithmic derivatives mean quotients of derivatives, so no choice of logarithm of a nonunit is needed. Combining with \eqref{eq:block} and $B(\partial)W_a/W_a=B(\partial)\log W_a+B(\partial\log W_a)$ gives \eqref{e:second}. At a boundary carry, $W_a$ has a factor $(m_0-m_i)^2$ whose Hessian contracts to zero. All remaining terms vanish there. Off the support both arrays vanish.

Finally expand $\LL\lambda$ using \eqref{e:operator}. Application of $\Delta^{m+\partial_L}$ replaces $L_Z$ by $pL_X$. In the polynomial of degree two, the product rule for $W_a$ gives the three coefficients from \eqref{eq:block} and \eqref{e:second}. Derivatives of $\lambda(pm+a)$ contribute a factor $p$ each. The degree $j$ entry is consequently $p^j$ times the entry at the original index $pm+a$, for $j=0,1,2$. Summation gives \eqref{e:quad}.
\end{proof}

The same calculation applies to any quadratic form on the $d+1$ indices annihilating the directions $e_i,e_0-e_i$ for $i>0$, and exponents $b_i\ge2$. In $C_m$ one then replaces $24$ by $B(e_0)\sum_i b_i$. Only the displayed four-variable case will be needed for the quadratic period of a double plane.

\subsection{Which second derivatives survive every carry?}
The quadratic form used above is selected by geometry. There is a
larger space selected by interpolation alone. We describe the entire
space for the convention that coefficients and their derivatives
are extended by zero off the support. This distinction is relevant
if one wants to repeat the calculation for other numbers of factors.

Let $J$ be a quadratic form in $d+1$ variables over $\Q_p$ and denote
its polarization by $J(z,w)$. For $0\le k_i\le n$ put
\begin{align*}
 T_{J,m}
 &=\sum_{i=1}^d b_i\left(
   J(e_i)H_{k_i}^{(2)}+
   J(e_0-e_i)H_{n-k_i}^{(2)}-
   J(e_0)H_n^{(2)}\right),\\
 C_{J,m}&=J(\mathbf B_m)/A_m+A_m T_{J,m}.
\end{align*}
Set $C_{J,m}=0$ off the support. Use the column of
Proposition~\ref{p:quad} with $J,C_{J,m}$ in place of $B,C_m$,
with all $d+1$ first derivatives.

\begin{proposition}\label{p:allquadratic}
The second digit identity \eqref{e:second} holds with these
replacements at every nonnegative index and every digit if and only if
\begin{equation}\label{e:carrytest}
 J(e_0-e_i)=0\qquad\text{for each }i\text{ with } b_i=2 .
\end{equation}
Consequently for every such form the exact transport
\eqref{e:quad} holds with middle block $pI_{d+1}$.
The space of allowed forms has dimension
$\binom{d+2}{2}-\#\{i:b_i=2\}$.
\end{proposition}
\begin{proof}
First suppose both indices are on the support. The differentiated
unit-block formula in Proposition~\ref{p:quad}, now retaining all
denominators of the binomial ratio, gives
\[
 J(\partial)\log W_a=p^2 T_{J,pm+a}-T_{J,m}.
\]
Indeed a factorial of a linear argument $u\cdot m$ contributes its
second logarithmic derivative times $J(u)$. The reciprocal factorials
reverse the signs. For a shortened block the separated factor
corrects precisely the term with zero residue. Dividing the first
derivative identity by $W_aA_m$ gives
\[
 \partial\log W_a=
       p\mathbf B_{pm+a}/A_{pm+a}-\mathbf B_m/A_m .
\]
Apply $J$ to this vector and add the preceding second logarithmic
derivative. Completing the square gives
\[
 \frac{J(\partial)W_a}{W_a}
   +2J(\partial\log W_a,\mathbf B_m/A_m)
   +\frac{C_{J,m}}{A_m}
   =p^2\frac{C_{J,pm+a}}{A_{pm+a}},
\]
which is the required identity.

If $m$ is off the support the larger index is also off it. Otherwise
the only possible obstruction is a digit with $a_i>a_0$ at a
boundary $m_i=m_0$. There is then a factor
$(m_0-m_i)^{b_i}$ in $W_a$. Two distinct obstructing factors,
or one with exponent at least three, kill every derivative of
order at most two. For a single obstructing factor of exponent
two write $W_a=(m_0-m_i)^2 U$. Its contribution at the boundary
is exactly $2U(m)J(e_0-e_i)$. This proves sufficiency. For
necessity take $m=0$, $a_i=1$ and all other digits zero.
The remaining factor $U(0)$ is nonzero by the explicit products
of Lemma~\ref{l:digit}. All other terms of the digit identity
vanish. Thus each displayed condition is necessary separately.
They are independent because the forms $z_i^2$ have evaluation
matrix the identity on these directions. The multiplication and
translation argument of Proposition~\ref{p:quad} now gives the
transport.
\end{proof}

For three squares the space has dimension seven. The one-dimensional
choice used for the double plane has additional properties, including
$J(e_i)=0$ and compatibility with the period quadric. The other
six independent choices give formal digit identities. Realizing
them as periods of the same geometric variation would require a
separate comparison. Even the seven identities together give no
automatic extra power of $p$ in Theorem~\ref{A}, as the next example
shows.

\section{Examples and limits of specialization}\label{s:examples}
When $b_i=2$, put $T_n(b,c)=[z^n](z^2+bz+c)^n$. Taking constant terms in $(1+z)^n(1+s/z)^n$ gives
\[
 \sum_k\binom nk^2s^k=(1+s)^n T_n(1,s/(1+s)^2).
\]
Thus $f=\sum v^n\prod_i T_n(1,u_i)$ with $u_i=s_i/(1+s_i)^2$ and $v=t\prod_i(1+s_i)$. Suppose on a one-variable germ with integral parameters one has $t(0)=0$ and $Q_i=\xi_i z^{c_i}$, where $c_i\ge0$ are integers, the $\xi_i$ are roots of unity of order prime to $p$, and $z$ is a local parameter. If $X^\sigma$ denotes coefficientwise unramified Frobenius, then $Y=X^\sigma(z^p)$ by uniqueness. Hence
\[
 K_r(k;X(z))\equiv
 \frac{f(X(z))}{f(X^\sigma(z^p))}
 K_{r-1}(k;X^\sigma(z^p))\pmod{p^{2r}} .
\]
Zero parameters are allowed by specialization. This describes how the result applies to the seven monomial curves of the trinomial problem once their mirror coordinates have been identified. Passing to a unit value of $t$ requires a separate continuation argument. A formal expansion at zero alone does not give such a specialization.

For a concrete example let $d=1$, $b_1=2$, $s=1$. Then $f=(1-4t)^{-1/2}$, $Q_1=1$ by symmetry, and $Q_0=t+2t^2+O(t^3)$. Thus $Y_1=1$ and $Y_0=t^p+2pt^{p+1}+O(t^{p+2})$. Replacing $Y$ by $X^p$ in Theorem~\ref{A} already fails at $r=1,k=0$, since the coefficient of $t^{p+1}$ in $f(X)/f(X^p)-f(X)/f(Y)$ is $4p$. The actual error $f(X)/f(Y)-K_1(0;X)$ at $p=5$ has coefficient $\binom{10}{5}-2=250$ at degree five and $\binom{12}{6}-4-20=900$ at degree six. The latter has valuation two. A uniform extra power of $p$ at height one is impossible.

\par\smallskip\noindent\textbf{Open question.}\enspace Which one-variable sections are preserved by the ambient
Frobenius lift? Without such compatibility the shorter block is
evaluated at the lifted tuple. Replacing it by the section at a
power of its parameter requires a separate calculation.

\section{Code and reproducibility}
The complete R10 archive, including the manuscript sources, code, input data and reference outputs, is deposited at \href{https://doi.org/10.5281/zenodo.25706167}{DOI 10.5281/zenodo.25706167}. The material for this study is in \path{Code/IV/}. The principal entry points are \path{Code/IV/check_formal.py}. The archive README and \path{Code/check_R10.sh} describe the cross-paper checks. Finite computational checks do not by themselves prove the geometric or motivic assertions.

All assertions are proved symbolically. The final one-variable example uses two binomial coefficients.
For an independent check, \texttt{check\_formal.py} uses rational power
series in python-flint 0.9.0 and inverts the lift by iteration. It
cross-multiplies the period quotient and checks twelve coefficients
starting at the first possible degree, using the complementary tails
for offset zero. The tests take $p=5,7$, heights $1,2,3$, offsets
$0,1,2$ and exponent tuples $(2),(3,4),(2,2,2),(2,3,4,5)$.
All 864 coefficient comparisons hold. The choices of the lower
parameters include negative values and vanishing individual binomial
sums. This check is independent of the interpolation code since the
blocks are formed by ordinary binomial powers.

\section*{Provenance}
This manuscript develops the authors' work on trinomial periods. AI assistance was used to develop the transfer argument, check calculations and prepare the text. The manuscript is intended for the authors' mathematical review. There is no claim of formal verification.

\end{document}